\documentclass[11pt]{article}
\usepackage[top=0.78in,bottom=0.78in,left=0.92in,right=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\mathrm d}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathcal H}
\title{A Uniform Variational Remainder for Higgs Dressing of a Fixed BPST Instanton}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a fixed four-dimensional BPST connection of radius $\rho$, we minimize the defining-doublet Higgs energy with kinetic coefficient $1/2$, quartic coefficient $\lambda/4$, and fixed framed vacuum $ve_\infty$. We prove that the infimum is
$\pi^2 v^2\rho^2+(\lambda\pi^2 v^4/2)\rho^4\log(1/\rho)+O_{v,\lambda}(\rho^4)$.
The logarithmic coefficient and the covariantly harmonic massless profile are known from constrained-instanton calculations. Our purpose is to give direct two-sided variational bounds uniform over all admissible doublets, without assuming a radial minimizer or solving perturbative field equations. A global pointwise inequality for the clamped norm deficit controls the nonlinear potential from below using the exact Dirichlet orthogonality and the ordinary Euclidean Kato--Sobolev bound. A smooth trial in a fixed physical annulus attains the matching order. The gauge field is not varied.
\end{abstract}

\section{Model and result}
The Higgs contribution to the small-instanton action has a logarithmic correction beyond quadratic order. In particular, Silvestrov \cite[Eqs.~(8), (9), (39)]{silvestrov} computes the coefficient in a fixed pure-instanton background, using the massless covariantly harmonic Higgs solution and its Dirichlet minimality. Here we establish the corresponding remainder bound for the actual infimum over arbitrary admissible Higgs sections. This is an elementary variational estimate, rather than a new logarithmic coefficient or a coupled constrained-instanton construction.

Let $r=|x|$ in Euclidean $\R^4$, $\rho>0$, and $B=r^2+\rho^2$. Take the defining complex doublet of $SU(2)$, with Pauli matrices $\sigma_a$ and generators $T_a=-i\sigma_a/2$. The gauge coupling is absorbed into the anti-Hermitian matrix connection. In the singular frame on $r>0$ write the usual charge-one BPST connection as
\begin{equation}
 A_i=\frac{2\rho^2}{r^2 B}\sum_{a=1}^3\sum_{j=1}^4
 \bar\eta^a_{ij}x_jT_a,\qquad D_i=\partial_i+A_i .
 \label{eq:A}
\end{equation}
Here $\bar\eta^a_{ij}=\epsilon_{aij}$ for $i,j\le 3$, $\bar\eta^a_{i4}=-\delta_{ai}$, $\bar\eta^a_{4i}=\delta_{ai}$ and $\bar\eta^a_{44}=0$. We exhibit a regular frame at the origin below. Fix $v>0$, $\lambda>0$ and a unit vector $e_\infty\in\C^2$ in the exterior singular frame. The connection is fixed for each $\rho$. Define
\begin{equation}
 \HH_\rho(\Phi)=\int_{\R^4}
 \left(\frac12 |D_A\Phi|^2+\frac{\lambda}{4}(|\Phi|^2-v^2)^2\right)\dd x,
 \qquad
 E_H(\rho)=\inf_{\Phi\in\A}\HH_\rho(\Phi).
 \label{eq:E}
\end{equation}
The covariant gradient norm sums the Hermitian doublet norm over four coordinate directions. The class $\A$ consists of all locally $H^1$ sections in regular gauges with finite displayed energy and prescribed homogeneous exterior vacuum:
\begin{equation}
 \Phi-ve_\infty\in L^4(\{r>1\})\quad\text{in the singular frame}.
 \label{eq:framed}
\end{equation}
No radial symmetry or existence of a minimizer is assumed. All radii are in fixed physical length units.

\begin{theorem}
For fixed $v,\lambda>0$ there exist $C<\infty$ and $\rho_0>0$, depending only on these constants and the fixed length unit, such that for $0<\rho<\rho_0$,
\begin{equation}
 \left|E_H(\rho)-\pi^2v^2\rho^2-
 \frac{\lambda\pi^2v^4}{2}\rho^4\log(1/\rho)\right|\le C\rho^4 .
 \label{eq:main}
\end{equation}
The lower bound is uniform over every $\Phi\in\A$. The matching upper bound is achieved in order by a smooth admissible trial exactly equal to $ve_\infty$ for $r\ge 2$ in the singular frame. Hence \eqref{eq:main} also holds for the infimum over smooth finite-energy fields with uniform pointwise exterior limit $ve_\infty$.
\end{theorem}

\section{Exact harmonic profile and kinetic energy}
Set $P=x_4I+i\sum_{a=1}^3x_a\sigma_a$, $P_i=\partial_i P$, and $g=P/r$ for $r>0$. Pauli multiplication gives
\begin{align}
 PP^\dagger=P^\dagger P&=r^2 I,\
 P_i^\dagger P_i&=I,\
 P_iP^\dagger+PP_i^\dagger&=2x_iI,\
 g^{-1}\partial_i g&=\frac{P^\dagger P_i-x_i I}{r^2}
 =\frac{2}{r^2}\sum_{a,j}\bar\eta^a_{ij}x_jT_a.
 \label{eq:pauli}
\end{align}
In particular $g\in SU(2)$ and \eqref{eq:A} equals $(\rho^2/B)g^{-1}\partial_i g$. Under the transformation $\Phi^{\rm reg}=g\Phi$ the connection becomes
\begin{equation}
 A_i^{\rm reg}=gA_i g^{-1}-(\partial_i g)g^{-1}
 =-\frac{P_iP^\dagger-x_i I}{B}.
 \label{eq:regular}
\end{equation}
Its numerator is linear in $x$, so it is smooth at the origin and gives a global regular frame. This transition preserves the covariant gradient norm and fixes the BPST geometry without truncating the connection.

Define the massless profile $\Phi_0=vf_\rho e_\infty$ in the singular frame, with $f_\rho=r/\sqrt B$. Its regular-frame representative is $vP e_\infty/\sqrt B$. Direct differentiation using \eqref{eq:regular} gives
\begin{equation}
 D_i^{\rm reg}(P/\sqrt B)
 =\frac{P_i}{\sqrt B}-\frac{x_i P}{B^{3/2}}
 -\frac{(P_iP^\dagger-x_i I)P}{B^{3/2}}
 =\frac{\rho^2P_i}{B^{3/2}} .
 \label{eq:deriv}
\end{equation}
Since $P_iP^\dagger P_i=2x_iP_i-P$ by \eqref{eq:pauli} and $\sum_i x_iP_i=P$, we have
$\sum_i(P_iP^\dagger-x_iI)P_i=-3P$. Applying $D_i^{\rm reg}$ once more to \eqref{eq:deriv}, summing, and using this identity yields
\[
 \sum_i D_i^{\rm reg}D_i^{\rm reg}(P/\sqrt B)
 =\rho^2 B^{-5/2}\left[-3P-\sum_i(P_iP^\dagger-x_iI)P_i\right]=0.
\]
Smoothness of the regular frame excludes a point source at zero. Hence $D_A^*D_A\Phi_0=0$ on all of $\R^4$. Each $P_i$ is unitary, so
\[
 |D_A\Phi_0|^2=\frac{4v^2\rho^4}{(r^2+\rho^2)^3}.
\]
With $|S^3|=2\pi^2$ and $s=r^2/\rho^2$, the half-Dirichlet energy is exactly
\begin{align}
 K_0&=\frac12\|D_A\Phi_0\|_2^2
 =4\pi^2v^2\rho^4\int_0^\infty\frac{r^3\dd r}{(r^2+\rho^2)^3}
 \notag\\
 &=2\pi^2 v^2\rho^2\int_0^\infty\frac{s\dd s}{(1+s)^3}
 =\pi^2 v^2\rho^2.
 \label{eq:K0}
\end{align}
The squared norm deficit is
\begin{equation}
 d=v^2-|\Phi_0|^2=\frac{v^2\rho^2}{r^2+\rho^2}\ge 0 .
 \label{eq:deficit}
\end{equation}
Its square is not integrable at infinity: $r^3d^2$ has a positive $1/r$ tail. Thus $\Phi_0$ is harmonic and finite-Dirichlet-energy but is not itself a finite-full-energy trial when $\lambda>0$.

\section{All-field affine Dirichlet identity}
First, the framed condition \eqref{eq:framed} is consistent with the natural finite-energy exterior constant. In the singular frame on $r>1$, $A=O_\rho(r^{-3})$ and $A\in L^2\cap L^4$. Finite energy implies $D_A\Phi\in L^2$ and $|\Phi|^2-v^2\in L^2$. Using the matrix operator norm for the collection $A$,
\[
 \|A\Phi\|_{2,r>1}^2\le v^2\|A\|_{2,r>1}^2
 +\|A\|_{4,r>1}^2\||\Phi|^2-v^2\|_{2,r>1}.
\]
Consequently $\nabla\Phi\in L^2$ there. Cutting off the inner ball gives a globally locally $H^1$ doublet $u$ in this frame with $\nabla u\in L^2(\R^4)$. The scale-independent Sobolev--Poincar\'e inequality on balls,
$\|u-u_{B_R}\|_{4,B_R}\le C\|\nabla u\|_{2,B_R}$,
implies boundedness of the means $u_{B_R}$ by restriction to $B_1$. A convergent subsequence of these constants and Fatou's lemma on increasing balls imply $u-a_\infty\in L^4$ for a constant $a_\infty\in\C^2$; it is unique because a nonzero constant is not in $L^4$. Its norm is $v$: outside a finite-measure exceptional set, both $|\Phi-a_\infty|$ and $\big||\Phi|^2-v^2\big|$ can be made arbitrarily small. A uniform pointwise vacuum limit must agree with $a_\infty$. The frame requirement is precisely $a_\infty=ve_\infty$.

For $\Phi\in\A$ put $w=\Phi-\Phi_0$ and $t=\|D_Aw\|_2$. The difference satisfies $D_Aw\in L^2$ and $w\in L^4$. For the latter, the exterior follows from \eqref{eq:framed} and $\Phi_0-ve_\infty=O_\rho(r^{-2})$; local integrability follows from ordinary $H^1$ in the smooth regular frame. Norms of the difference are gauge invariant because the two fields use the same transition.

Let $\theta_R$ be a smooth scalar cutoff equal to one on $B_R$, zero outside $B_{2R}$, with $|\nabla\theta_R|\le C/R$. Then
\[
 \|D_A(\theta_Rw)-D_Aw\|_2\le
 \|(1-\theta_R)D_Aw\|_2+
 \|\nabla\theta_R\|_4\|w\|_{4,B_{2R}\setminus B_R}\longrightarrow 0.
\]
The first term is an $L^2$ tail and the cutoff derivative has bounded $L^4$ norm. Each compactly supported $H^1$ difference is approximable by smooth compactly supported sections in the regular frame, where the connection is bounded on that support. We may test the exact harmonic equation with $\theta_R w$, then pass to the limit. It follows that $\int\langle D_A\Phi_0,D_Aw\rangle\dd x=0$. Therefore
\begin{equation}
 \frac12\|D_A\Phi\|_2^2=K_0+\tfrac12 t^2 .
 \label{eq:orth}
\end{equation}
This is exact, including all nonradial variations.

The unitary connection also gives $|\nabla|w||\le |D_Aw|$: away from zero, $\partial_i|w|=\operatorname{Re}\langle w,D_iw\rangle/|w|$, and the weak inequality extends across zeros by norm regularization. Applying the ordinary four-dimensional homogeneous Sobolev inequality to $|w|\in L^4$ with square-integrable gradient (using the same cutoff argument) gives
\begin{equation}
 \|w\|_4\le S\,t,
 \label{eq:sob}
\end{equation}
with a fixed Euclidean constant $S$ independent of $\rho$. No scale-dependent covariant coercivity estimate is required.

\section{The lower bound from a clamped norm deficit}
In the fixed physical ball $B_1$ define $P_0=(\lambda/4)\int_{B_1}d^2$. The exact integral, for any fixed $R>0$, is
\begin{align}
 J_\rho(R)&=\int_0^R\frac{r^3\dd r}{(r^2+\rho^2)^2}
 =\frac12\left[\log\frac{R^2+\rho^2}{\rho^2}
 +\frac{\rho^2}{R^2+\rho^2}-1\right]\notag\\
 &=\log(R/\rho)-\frac12+O_R(\rho^2).
 \label{eq:J}
\end{align}
In particular
\begin{equation}
 P_0=\frac{\lambda\pi^2v^4}{2}\rho^4J_\rho(1)
 =\frac{\lambda\pi^2v^4}{2}\rho^4\log(1/\rho)+O_{v,\lambda}(\rho^4).
 \label{eq:P0}
\end{equation}

We now bound the possible reduction of this potential by an arbitrary section relative to the reference profile. Pointwise let $u=|\Phi_0|\le v$, $b=\min(|\Phi|,v)$ and $h=|w|$. Clamping is a scalar comparison, not a replacement of the field. The map $a\mapsto\min(a,v)$ is $1$-Lipschitz and $u\le v$, so $|b-u|\le h$. Since $b,u\in[0,v]$,
\[
 v^2-b^2=d-(b^2-u^2)\ge d-2vh.
\]
The left side is nonnegative. Writing $x_+=\max(x,0)$, we obtain the globally valid inequality
\begin{equation}
 (|\Phi|^2-v^2)^2\ge(v^2-b^2)^2
 \ge (d-2vh)_+^2\ge d^2-4vdh.
 \label{eq:clamp}
\end{equation}
For the last inequality, either $d\ge 2vh$ and expansion drops a nonnegative square, or $d<2vh$ and the right side is nonpositive. This comparison does not require small $w$ or an a priori upper bound on $|\Phi|$.

Discarding the nonnegative potential outside $B_1$, and using \eqref{eq:orth}, \eqref{eq:sob}, \eqref{eq:clamp}, H\"older's inequality and completion of a square, we get
\begin{align}
 \HH_\rho(\Phi)&\ge K_0+P_0+\frac{t^2}{2}
 -\lambda vS\|d\|_{4/3,B_1}t\notag\\
 &\ge K_0+P_0-\frac{\lambda^2v^2 S^2}{2}\|d\|_{4/3,B_1}^2.
 \label{eq:lower}
\end{align}
The deficit admits the elementary bound $d\le v^2\rho^2/r^2$, which is in $L^{4/3}(B_1)$, so
\[
 \|d\|_{4/3,B_1}\le v^2\rho^2
 \left(2\pi^2\int_0^1r^{3-8/3}\dd r\right)^{3/4}
 =v^2\rho^2(3\pi^2/2)^{3/4}.
\]
Thus the lower remainder loss in \eqref{eq:lower} is at most
$\tfrac12\lambda^2v^6S^2(3\pi^2/2)^{3/2}\rho^4$.
This lower bound is uniform over the entire admissible class, even for fields far from $\Phi_0$. It does not involve a quadratic-norm error requiring absorption.

\section{Matching upper bound and scope}
Choose a fixed smooth radial $\chi$ with $0\le\chi\le 1$, equal to one for $r\le 1$, zero for $r\ge 2$. Let
\[
 \Phi_{\rm tr}=v[1-\chi(r)(1-f_\rho(r))]e_\infty,\qquad
 w_{\rm tr}=\Phi_{\rm tr}-\Phi_0=v(1-\chi)(1-f_\rho)e_\infty
\]
in the singular frame. The trial agrees with $\Phi_0$ near zero, hence is smooth in the regular frame, and agrees exactly with the prescribed vacuum outside $B_2$. Its quartic contribution is $P_0$ on $B_1$ and zero outside $B_2$. In the shell use $1-(1+a)^{-1/2}\le a/2$ for $a\ge0$ to get
$0\le v^2-|\Phi_{\rm tr}|^2\le 2v^2(1-f_\rho)\le v^2\rho^2/r^2$.
The shell potential is therefore at most $(\lambda\pi^2v^4/2)\rho^4\log2$.

For $r\ge1$, $|w_{\rm tr}|\le v\rho^2/(2r^2)$ and
\[
 |\nabla w_{\rm tr}|\le
 v\rho^2\left[r^{-3}+
 \frac{\|\chi'\|_\infty}{2r^2}\mathbf1_{[1,2]}(r)\right].
\]
Meanwhile $|A|\le C\rho^2r^{-3}$ there by \eqref{eq:A}. These estimates give $\|\nabla w_{\rm tr}\|_2^2=O_v(\rho^4)$ (with fixed $\chi$) and $\|A w_{\rm tr}\|_2^2=O_v(\rho^8)$ by direct radial integration; the difference is zero near zero. Thus $\|D_Aw_{\rm tr}\|_2^2=O_v(\rho^4)$ and \eqref{eq:orth} yields exactly the kinetic comparison required at fourth order. The trial has finite energy and
\[
 E_H(\rho)\le \HH_\rho(\Phi_{\rm tr})
 \le K_0+P_0+O_{v,\lambda}(\rho^4).
\]
Together with \eqref{eq:lower}, \eqref{eq:K0} and \eqref{eq:P0} this proves \eqref{eq:main}. Changing the fixed physical length unit in the logarithm changes only the bounded fourth-order remainder.

\paragraph{Relation to prior work.}
Silvestrov \cite[arXiv version, Eqs.~(8), (9), (39)]{silvestrov} uses quartic coefficient $\lambda_S/8$, so matching the current normalization gives $\lambda_S=2\lambda$ and radial Higgs mass squared $m_h^2=\lambda_Sv^2$. The fixed-background logarithmic coefficient stated there, $\pi^2v^2m_h^2/4$, is exactly $\lambda\pi^2v^4/2$. That calculation also recognizes the divergence of the unmodified profile's quartic action and the fixed-background Dirichlet minimum of the harmonic profile. Neither the coefficient, profile, nor kinetic-minimizing idea is claimed as new. The direct contribution of the present note is the uniform all-section variational error estimate, notably the simple clamped comparison \eqref{eq:clamp}. Nielsen and Nielsen \cite[Sec.~III]{nielsen} study perturbative coupled constrained field equations and far-tail matching. Unlike those coupled constructions, our connection is fixed.

For positive fixed $v,\lambda$, \eqref{eq:main} excludes any bounded coefficient times $\rho^4$ as the entire correction beyond the quadratic term of the actual fixed-connection Higgs infimum: $(E_H-K_0)/\rho^4$ diverges logarithmically. No sharp bounded fourth-order coefficient is asserted. The theorem is a static small-radius statement, not a minimization over gauge fields, a differentiable asymptotic for $\partial_\rho E_H$, a modulation equation, or a nonlinear Yang--Mills--Higgs evolution result.

\paragraph{Reproducibility.}
The accompanying two symbolic diagnostics independently verify the Pauli matrices, gauge transition, radial and regular-frame identities, kinetic coefficient, logarithmic integral, and clamped-deficit algebra. The all-field estimate rests on the analytic proof above.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research and manuscript preparation.


\begin{thebibliography}{9}
\bibitem{silvestrov}
P.~G.~Silvestrov, Constrained instanton and baryon number non-conservation at high energies,
\emph{Phys. Lett. B} \textbf{323} (1994), 25--35.
\href{https://arxiv.org/abs/hep-ph/9212215}{arXiv:hep-ph/9212215}.
\bibitem{nielsen}
M.~Nielsen and N.~K.~Nielsen, Explicit construction of constrained instantons,
\emph{Phys. Rev. D} \textbf{61} (2000), 105020.
\href{https://arxiv.org/abs/hep-th/9912006}{arXiv:hep-th/9912006}.
\end{thebibliography}
\end{document}